\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\Prob}{\mathbb P}

\newcommand{\ind}{\mathbf 1}
\newcommand{\RR}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\sites}{\mathcal W}

\hypersetup{
  pdftitle={Statistical information in exact Hamming counts on a phylogenetic tree},
  pdfauthor={Formal Phylogenetics},
  pdfsubject={Comparison of distance and alignment observations for tree reconstruction},
  pdfkeywords={phylogeny, Hamming distance, statistical experiments, sample complexity}
}

\title[Information in exact Hamming counts]{Statistical information in exact Hamming
counts on a phylogenetic tree}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
Roch suggested that likelihood methods might need fewer sites than
distance methods to reconstruct a phylogenetic tree. At logarithmic
sequence length, full alignments and exact Hamming counts have the
same optimal leading constant for vanishing error under Jukes--Cantor
with fixed positive branch bounds. The complete count matrix permits
simulation of the alignment with exponentially small error in the
number of leaves.

The counts determine a linear space of vectors indexed by leaves.
With high probability its binary vectors indicate exactly the
sets of leaves defined by choosing a subset of letters at one site.
This recovers the site partitions up to order. By symmetry we can
assign the missing letter names and site order at random.

The simulation extends to sublinear sequence lengths on binary trees
with a fixed positive lower bound on internal lengths, even if every
terminal length is zero. With fixed positive bounds on all lengths,
we further prove equality at every fixed confidence.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
A DNA alignment records which letter each species carries at each site.
The Hamming count for a pair of species says only how many sites
distinguish them. Can a method that sees the alignment reconstruct the
tree from appreciably fewer sites than a method that sees all the counts?

In 2010 Roch~\cite[equation (3) and p.~1379]{roch} suggested that
likelihood methods might improve the constants in sequence-length
bounds for distance methods. In the Jukes--Cantor model his bounds have
the forms
\[
 C_0 f^{-2}\log n
 \qquad\text{and}\qquad
 C_1 f^{-2} e^{C_2\Delta}\log n
\]
below and above a threshold for the longest branch, respectively.
Here $n$ is the number of leaves, $0<f\le1$ bounds branch lengths
from below, and $\Delta$ is the maximum, over edges, of the shortest
leaf-to-leaf distance across that edge. The constants are independent
of $f,\Delta,n$. The first can depend on the upper bound for branch lengths.

The comparison below separates loss of information in forming
distances from the performance of particular algorithms. Both procedures may randomize. They know the model family
and the number $k$ of sites. One observes the full alignment $X$. The other observes
exactly the integers
\[
 H_{ij}=\#\{t:X_{it}\ne X_{jt}\},\qquad 1\le i,j\le n .
\]
All entries refer to the same sites. The dependence among them is
essential.

\subsection{The answer}
For short alignments the counts usually determine which leaves agree
at each site, up to a permutation of the sites. In the symmetric model
the missing site order and letter names carry no information about the tree.

In the symmetric model, sites are independent and identically
distributed. The root is uniform on $[r]$, $r\ge2$. Independently
on each edge $e$, the child copies the parent or, with probability
$u_e$, draws a fresh uniform letter. Jukes--Cantor has $r=4$.

\begin{mainanswer}\label{main}
Suppose every terminal edge has $u_e\ge\tau>0$ for fixed $\tau$.
For any $c>0$ and $k=\lceil c\log n\rceil$, a single randomized
procedure using only $H$ simulates the full alignment with total
variation error at most $e^{-a n}$ for all sufficiently large $n$,
where $a>0$ is uniform over the trees. For fixed $c,r$ its expected running time
is polynomial in $n$.

Consequently the optimal worst-case risks for any loss in $[0,1]$
differ by at most $e^{-a n}$. The coefficients $c$ that allow uniformly
vanishing probability of topology error are identical for the two
observations.
\end{mainanswer}

Thus even exact maximum likelihood can be run on simulated data
at the same length. This leaves comparisons of specific algorithms
open. Clipping large distances may discard some required counts.

\subsection{Extensions}
Does the conclusion require mutations on every terminal branch?
A tree can contain many independent opportunities for mutation even
when every terminal branch has length zero.

\begin{extension}[Short terminal branches, Section~\ref{sec:paths}]\label{ext:paths}
On unrooted binary trees with $n\ge4$, it suffices that
$u_e\ge\tau>0$ on the internal edges. Terminal lengths may be arbitrary.
The exponential error bound for simulation holds throughout $k=o(n)$.
More generally, it holds whenever a fixed positive fraction of the tips
can be ordered so that each contributes a path segment unused by
earlier tips with refresh probability at least $\tau$.
\end{extension}

Roch measures sequence length at a prescribed confidence. A small
additive error in risk may cross an exact confidence threshold. For
the full class of binary trees the leading coefficient is insensitive
to the choice of threshold.

\begin{extension}[Prescribed confidence, Section~\ref{sec:confidence}]\label{ext:confidence}
Take all unrooted binary trees with labelled leaves and edge lengths
in a fixed interval $[f,g]$, $0<f\le g<\infty$. For either observation
and $0<b<1$, take the infimum of $c>0$ for which success in recovering
the topology at $\lceil c\log n\rceil$ sites can be guaranteed with
probability at least $b$ for all sufficiently large $n$. This infimum
is the same for every $b$ and both observations. It equals the infimum
for uniformly vanishing error, allowing the value $+\infty$.
\end{extension}

\subsection{Prior work}
Roch's distance methods can use joint empirical state tables for pairs
of leaves~\cite[Definitions 7 and 8]{phase}. His logarithmic bound
for general binary trees in the short-edge regime assumes a known
rate matrix and a mesh of permitted lengths~\cite[Theorem 3]{phase}.
Roch and Sly~\cite[Theorem 1]{rs} proved a logarithmic bound for maximum
likelihood on discretized short trees. Our comparison applies to
continuous lengths and makes no assumption about the value or finiteness
of the optimal logarithmic coefficient.

Each site contributes one unit to pairs in different classes of its
partition. The representation of a Hamming metric as a sum of such
multicuts is classical~\cite[Proposition 4.2.9]{dl}. Different
alignments can yield identical distances, as illustrated by Barrett
et al.~\cite[Figure 2]{barrett}. Uniqueness here is a probabilistic
conclusion.

For binary data a centered encoding turns the reconstruction problem
into a search for sign vectors in a linear space. Odlyzko~\cite{od} quantified the probability of
extra sign vectors in the span of independent uniform sign vectors.
Slawski, Hein and Lutsik~\cite[Algorithm 1]{shl} enumerate binary
vectors by prescribing their values on basis rows. Kueng and
Tropp~\cite{kt} recover sign components of a correlation matrix in
polynomial time under Schur independence. Earlier work of Formal
Phylogenetics~\cite{pair} gives a risk comparison for full pair-state
tables and, in the binary symmetric case, for Hamming counts.
For $r>2$, one scalar count per pair must distinguish contributions
from sites having several different letters. We prove uniqueness for
these data under a conditional probability bound that permits
dependence between leaves.

\subsection{Proof strategy}
The counts determine a Gram matrix. Its column space consists of
functions obtained by adding a contribution from each site and
evaluating the sum on the observed leaf sequences. A function taking
only the values zero and one on the leaves might take other values
on unobserved sequences. We bound the probability that any such
function exists. Every new leaf either tests a candidate function or
reduces the dimension of the remaining choices. Once all the tests
extend to the entire word space, equality of count matrices forces
a permutation of sites and their letters.

The spread of possible letters is what makes each test informative.
It comes from a segment of the next leaf path that has had no effect
on the observations so far. Such segments suffice for the comparison
of risks. To handle an exact confidence threshold we use a different
property of the tree class, the ability to join small trees so that
success on the larger tree requires correct decisions on every block.

\section{Proof of the main theorem}\label{sec:proof}

We first work with any distribution on $n$ words of length $k\ge1$.
There are infinitely many additive functions to test, even on this
finite word space. A dimension bound controls all of them.
We then recover the site partitions and check the hypothesis on trees.

\subsection{A local test}
Write $\sites=[r]^k$. Call a function $F\colon\sites\to\RR$ additive
if it has the form
\[
 F_v(w)=\sum_{t=1}^k v_{t,w_t},\qquad v\in\RR^{k\times r}.
\]
This class includes constants. Say that $X$ is good if every additive
function taking values in $\{0,1\}$ on its rows is Boolean on all of
$\sites$. On a good sample two additive functions agreeing on the rows
agree everywhere. Indeed, their difference and twice their difference
are Boolean, so both vanish.

Fix an ordered selection of $m$ rows. Suppose that after any history
of earlier selected rows, and given the letters outside any one or
two positions of the next row, every completion of those positions
has conditional probability at least $\gamma$, with $0<\gamma\le1$.
We call this the \emph{spread condition}. It applies only to
conditioning events of positive probability. Neither the selection
nor its order is supplied to the decoder.

\begin{lemma}\label{lem:local}
If $F_v$ fails to be Boolean on $\sites$, there is a set of at most
two positions such that every assignment outside it has a completion
where $F_v$ fails. Under the spread condition the chance that $F_v$
is Boolean on the next row, given the history, is at most $1-\gamma$.
\end{lemma}
\begin{proof}
If at most one summand varies, choose a letter where the test fails,
using an arbitrary position for a constant function. Otherwise choose
two varying summands and two distinct values of each. Whatever the
other summands, the four sums take at least three distinct values.
Indeed the smallest, the largest, and either of the two intermediate
sums are distinct. Apply the completion bound and average over the
other letters.
\end{proof}

\begin{lemma}\label{lem:dimension}
Under the spread condition,
\begin{equation}\label{eq:eps}
 \Prob\{X\text{ is not good}\}\le
 \eps(m,k,r,\gamma):=(4/\gamma)^{kr}(1-\gamma/2)^m .
\end{equation}
\end{lemma}
\begin{proof}
Put $L=4/\gamma$ and $\rho=1-\gamma/2$. After a fixed history let
$S$ be any family of coefficient arrays whose functions fail to be
Boolean somewhere on $\sites$. Suppose that all differences $u-v$
with $u,v\in S$ belong to a subspace $K$ of dimension $d$. With $j$
selected rows still to come, the conditional probability that some
member of $S$ takes Boolean values on all of them is at most
$L^d\rho^j$.

Induct on $j$. The assertion is immediate for $j=0$ or $S$ empty.
Otherwise fix $v\in S$ before seeing the next row $w$. If evaluation
at $w$ vanishes on $K$, all members agree there. This case contributes
at most $(1-\gamma)L^d\rho^{j-1}$ by Lemma~\ref{lem:local} and
induction on the remaining rows. For every other $w$, split the
survivors according to whether their value is zero or one. Within
each part the differences lie in the kernel of evaluation on $K$,
of dimension $d-1$. Induction for each realized $w$, followed by a
union bound and averaging, gives at most $2L^{d-1}\rho^{j-1}$ from
this case. Since $1-\gamma+2/L=\rho$, the induction follows.

Use the entire coefficient space for $K$ and all the functions
failing somewhere for the initial family. Failure of goodness requires
one of them to pass on all the selected rows.
\end{proof}

\subsection{Which alignments give the same counts?}
Write $\mathcal O(x)$ for the orbit of an alignment $x$ under site
permutations and independent permutations of the alphabet at each
site. These operations preserve $H$. Conversely, matching the
partitions of the leaves at each site, allowing a reordering of sites,
suffices to put two alignments in the same orbit. A bijection of the
used letters extends to one of the alphabet.

\begin{lemma}\label{lem:orbit}
If $x$ is good, then $\{y:H(y)=H(x)\}=\mathcal O(x)$.
\end{lemma}
\begin{proof}
For each site $t$ and letter $a$ define $D(x)_{i,(t,a)}=\ind_{x_{it}=a}$.
Its Gram matrix is
\[
 D(x)D(x)^{\mathsf T}= k\one\one^{\mathsf T}-H(x).
\]
The image of a real matrix $D$ equals the image of $DD^{\mathsf T}$
since their orthogonal complements are both $\ker D^{\mathsf T}$.
If $H(y)=H(x)$, every column of $D(y)$ is therefore the restriction
to the rows of $x$ of an additive function. By goodness these
extensions are Boolean. At each output site their sum over the
letters is identically one, since it is additive and equals one
on the sample. They define a map $T\colon\sites\to\sites$ with
$T(x_i)=y_i$.

Let $M(w,z)$ count matching letters. For fixed $z$, the functions
$M(w,z)$ and $M(Tw,Tz)$ are additive in $w$, by the construction of
the letter indicators. For $z=x_j$ they agree on all $x_i$ and hence
on every $w$. Fixing such a $w$ and applying the argument in the other
variable gives equality for all $w,z$. Thus $T$ is an isometry, and
it is bijective by finiteness.

Every output letter indicator is nonconstant by surjectivity.
A Boolean additive function can have only one varying summand,
since a nonzero change in one summand forces both endpoint
values, whatever the other summands. All the letter indicators
of a given output site must depend on the same input site. Otherwise
one could make two of them equal to one simultaneously by choosing
the two input letters separately. Every input site must occur, since
$T$ is injective. The resulting map of sites is a permutation, and
surjectivity at each output site makes the letter map a bijection.
\end{proof}

\subsection{Likelihood and risk}
For a law $p$ on alignments, write $p_H$ for the induced law of $H$.
A simulation kernel assigns a distribution on alignments to every
count matrix. Denote by $Kp_H$ its output law. We use total variation
in the convention $\|p-q\|_{\rm TV}=\sup_A |p(A)-q(A)|$.

\begin{lemma}\label{lem:simulate}
Suppose $p$ is constant on each orbit. On any fibre of $H$ consisting
of one orbit,
\begin{equation}\label{eq:likelihood}
 p_H(H(x))=|\mathcal O(x)|\,p(x).
\end{equation}
There is a common kernel $K$ for all such laws with
$\|Kp_H-p\|_{\rm TV}$ at most the probability that the observed fibre
contains several orbits.
\end{lemma}
\begin{proof}
For each realizable matrix choose a representative alignment, then
draw uniformly from its orbit. Elsewhere take a fixed output.
Averaging any function $g\colon\sites^n\to[0,1]$ over the true orbit
leaves its expectation unchanged, by summing separately over the
orbits. The simulated average equals this average on every single-orbit
fibre and differs by at most one elsewhere. Taking event indicators
proves the bound. Summing the common mass on the fibre gives
\eqref{eq:likelihood}.
\end{proof}

\begin{proposition}\label{prop:experiment}
Under the spread condition the probability of several orbits in the
observed fibre is at most $\eps(m,k,r,\gamma)$. For orbit-invariant
laws the same bound holds for simulation error, uniformly over the
laws and their witnessing orders.
\end{proposition}
\begin{proof}
Apply Lemmas~\ref{lem:dimension}, \ref{lem:orbit} and~\ref{lem:simulate}.
\end{proof}

The factor in~\eqref{eq:likelihood} is independent of the parameter.
Thus on these fibres even the sets of likelihood maximizers agree.
For any decision rule, take $g(x)$ to be its expected loss at a fixed
parameter given $x$, averaging any internal randomness. The simulation
bound applies to this $g$ at every parameter. Taking the supremum
over parameters and then the infimum over rules bounds the excess
minimax risk of observing $H$. This excess is nonnegative because
$X$ gives $H$ directly.

\subsection{Finding a representative}
To implement the simulation efficiently on good inputs, center the
columns of $D(x)$ by subtracting $1/r$ from each entry, obtaining $Z$.
The observed matrix gives
\[
 G=ZZ^{\mathsf T}= k(1-1/r)\one\one^{\mathsf T}-H(x).
\]
The centered additive functions on $\sites$, those of mean zero
under the uniform word, have dimension $d=k(r-1)$. Indeed each
summand may be chosen of mean zero and then the decomposition is
unique by varying one coordinate at a time. For good $x$, restriction
is injective. It follows that $G$ has rank $d$ and its image is
exactly the restricted centered space.

Put $J=\{-1/r,1-1/r\}$. Any vector in $\operatorname{im}G\cap J^n$
extends, after adding $1/r$, to an additive Boolean function of mean
$1/r$. It must be a single letter indicator, since it depends on one
coordinate and is one on exactly one of its $r$ letters. Hence the
intersection consists precisely of the $kr$ distinct columns of $Z$.

Select independent rows $B$ of $G$ by elimination. The corresponding
rows of $Z$ are independent, so $G_{BB}$ is invertible. Enumerate
$b\in J^d$ and retain $G_{\cdot B}G_{BB}^{-1}b$ whenever it belongs
to $J^n$. This is the basis-row enumeration of~\cite{shl}. It finds
the entire intersection because restriction to $B$ is injective
on the image. To group these columns into sites, form their matrix
in any order and find a basis of its nullspace. A relation among
centered indicators on the sample holds throughout $\sites$.
Varying one letter shows that its coefficients are constant within
each site, and any such coefficients give a relation. Thus two
columns belong to the same site exactly when their coefficients
agree in every basis relation. Within each group the larger entries
give the letter classes.

Reject an unexpected rank, column count, group size or partition,
or a failure to reproduce $H$. On rejection output any fixed alignment.
On acceptance apply a uniform site permutation and independent uniform
letter permutations to the representative. This is uniform on its orbit
since each image has equally many preimages under the group action.
On every fibre containing a good sample this procedure succeeds, so
the same averaging proof bounds its error by~\eqref{eq:eps}.
Elimination and grouping take polynomial time. After forming the
transfer matrix, enumeration takes $O(nd\,2^d)$ arithmetic operations.
Clearing denominators by $r$ gives integer inputs of size $O(kr)$
in absolute value. Minor bounds for exact elimination give polynomial
bit lengths. Uniform permutations can be drawn in polynomial expected
bit time.

\subsection{From edges to the spread condition}
Orient the tree from a root. For length $\ell$ in expected substitutions
per site, $u(\ell)=1-\exp(-r\ell/(r-1))$. Call an initial segment of a tip's path
toward the root fresh if none of its edges belongs to the paths
of earlier selected tips. Its refresh probability is
$1-\prod_{e\text{ in the segment}}(1-u_e)$.

\begin{lemma}\label{lem:tree}
The symmetric model is orbit-invariant. If each of $m$ ordered tips
has a fresh segment of refresh probability at least $\tau$, the
spread condition holds with $\gamma=(\tau/r)^2$.
\end{lemma}
\begin{proof}
At one site mark each edge independently with probability $u_e$.
Give each edge and the root independent uniform colors, independently
of the marks. A tip takes the color of the first marked edge on its
path toward the root, or the root color in the absence of a mark.
This realizes the transition law. A permutation of all the colors
preserves its distribution, and the sites are independent and
identically distributed.

The event specifying the past depends only on marks and colors outside
the fresh segment. Conditioning on such a history therefore preserves the probability
that the segment contains a mark. If it does contain one,
the color of the first such mark is uniform and independent of
the past. Each possible next letter thus has probability at least
$\delta=\tau/r$. Conditioning on the previous rows imposes separate
conditions at the different sites. Independence across sites survives
this conditioning. Prescribing one or two further letters, even given
the remaining letters of the row, therefore costs a probability factor
of at least $\delta^2$.
\end{proof}

\begin{proof}[Proof of the main theorem]
Each terminal edge is fresh, so take $m=n$ in Lemma~\ref{lem:tree}
and Proposition~\ref{prop:experiment}. More generally,
\[
 \log\eps(m,k,r,\gamma)\le kr\log(4/\gamma)-m\gamma/2
 \le -m\gamma/4
\]
for fixed $r,\gamma$ and sufficiently large $m$ with $k=o(m)$.
For the stated logarithmic length the enumeration is polynomial in
$n$. The risk comparison follows from the simulation bound, and the
error for a topology decision is a loss in $[0,1]$.
\end{proof}
\section{Fresh paths and short terminal branches}\label{sec:paths}

The leaves used in the probability bound need not include all the
leaves to be decoded. One representative of each leaf parent can
supply a fresh segment for the entire sample.

\begin{proof}[Proof of Theorem~\ref{ext:paths}]
If $m\ge\alpha n$ tips admit the stated order, with fixed $\alpha>0$,
Lemma~\ref{lem:tree} and Proposition~\ref{prop:experiment} bound the
simulation error by $\eps(m,k,r,(\tau/r)^2)$. The exponential estimate
in the main proof applies because $k=o(m)$.

Root a binary tree at an internal vertex. The root can be moved
without changing the leaf law since the transition matrices are
symmetric and the root is uniform. Add a stem above the root with
refresh probability $\tau$ and start with a uniform state at its
upper endpoint. This leaves the law unchanged. Every leaf parent
has an incoming edge with refresh probability at least $\tau$.
Number the incoming edges so that ancestors precede descendants.

No parent has more than two leaf children when $n\ge4$. Select one
leaf per parent and order the selected leaves by the numbers of the
incoming edges. The terminal edge is unique to its leaf. The edge
entering its parent lies on no earlier selected path, since such a
path would belong to a leaf of the same parent or of a descendant.
These two edges give a fresh segment. More generally, if at most
$d$ leaves share a parent, the argument supplies $m\ge n/d$ and
the error is at most $\eps(\lfloor n/d\rfloor,k,r,(\tau/r)^2)$.
\end{proof}

\subsection{When more leaves give no new information}
A large number of leaves alone does not suffice. Consider a symmetric
star with four leaves, four sites and any fixed $r\ge2$. Use the
letters 1 and 2 and read the entries below as columns.
\[
 \begin{array}{c|cccc}
  x&1111&1122&1212&1221\\
  y&2111&1211&1121&1112
 \end{array}
\]
Every off-diagonal count is two for both alignments. Give all
branches length $t$. As $t\downarrow0$, the probabilities of a
specified constant, singleton and balanced column have respective
orders $1,t,t^2$. Indeed the fewest changes are obtained by taking
a most frequent letter at the root. The probability ratio
$p_t(x)/p_t(y)$ therefore tends to zero. As $t\to\infty$ it tends
to one, since the leaves become independent and uniform.

Choose two fixed positive lengths where these ratios differ.
The likelihood ratios for testing the lengths at $x$ and $y$ are
different. Taking prior odds strictly between the corresponding
decision thresholds makes the optimal decisions opposite and strict.
Any rule using $H$ must use the same decision distribution at both
observations, hence has a strictly larger Bayes error.

Replace each tip by a group of identical copies on zero-length
branches, keeping at least one representative of each group.
Each experiment is equivalent to its four-tip counterpart, by
copying in one direction and restricting in the other. Thus the
gap persists as $n$ grows with $k=4$. A binary refinement with
zero-length edges has the same law. Giving the added edges positive
lengths with sum tending to zero preserves the limiting gap, since the
chance of any refresh on them at any site tends to zero.

\section{The leading constant at prescribed confidence}\label{sec:confidence}

An additive comparison of risks does not by itself transfer a
guarantee at an exact threshold. We use the fact that a large binary
tree can encode many independent topology decisions. We first show
why success on all of them requires high success on one.

\subsection{Independent decisions}
Let the observation and action sets be finite. For parameter $\theta$,
write $G_\theta(x,a)$ for the probability of $x$ times the indicator
that $a$ is correct. A deterministic rule $g$ has success
$\sum_xG_\theta(x,g(x))$. A randomized rule is a mixture of such maps,
since its choices for every possible input can be sampled in advance.

\begin{lemma}\label{lem:product}
Suppose a rule on $M$ independent instances, with possibly different
parameters, guarantees probability at least $b$ of getting all
answers right. If $s\ge0$ and $s^M<b$, a rule on one instance
guarantees success at least $s$.
\end{lemma}
\begin{proof}
Otherwise the closed constraints requiring success at least $s$
for each parameter have empty intersection in the compact simplex
of mixed rules. Some finite subfamily already has empty intersection.
On this subfamily the maximal worst-case success is strictly below
$s$, by compactness. Finite minimax~\cite{sion} supplies a prior
$\pi$ for which every rule has average success below $s$. The payoff
is bilinear on the two finite probability simplexes, so the compactness
and convexity hypotheses hold. The best average success is
\[
 v=\sum_x\max_a\sum_\theta\pi(\theta)G_\theta(x,a),
\]
since the choice at each $x$ can be made separately.
Under the product prior the best probability of simultaneous success
is $v^M$. Indeed for each observation vector the averaged payoff is a
product of nonnegative factors, one for each action coordinate.
Maximizing it and summing over observation vectors both factor.
Thus $b\le v^M\le s^M$, a contradiction.
\end{proof}

\subsection{Attaching trees at a specified state}
\begin{lemma}\label{lem:anchor}
Choose an anchor leaf of a symmetric tree and prescribe its word $z$.
In each site interchange the observed anchor letter with the
corresponding letter of $z$ throughout the tree's observed alignment.
The result has the law conditional on anchor word $z$.
\end{lemma}
\begin{proof}
Every output with anchor $z$ has one preimage for each of the $r^k$
possible original anchor words. Undo the corresponding interchanges
to get that preimage. All have the same mass as the output by orbit
invariance. The anchor word is uniform, so multiplication by $r^k$
gives exactly the conditional mass.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:confidence}]
Suppose the full alignment allows success $b>0$ at
$\lceil c\log n\rceil$ sites for all sufficiently large $n$.
Fix $c'>c$ and $0<s<1$. Choose a fixed $M\ge3$ with $s^M<b$.
We turn a rule on $N=M(n-1)$ leaves into a rule for $M$ independent
$n$-leaf instances, each with a designated anchor.

Take a fixed unrooted binary tree on $M$ leaves with permitted
lengths. Delete its leaves and their incident edges. For each deleted
leaf identify the corresponding instance's anchor with the former
parent of that leaf, retaining the edge from the anchor into the
instance. Even where two anchors meet, each deleted edge has been
replaced by one edge, so the resulting tree is binary. Every edge
length belongs to $[f,g]$. Its leaves are the nonanchors, with labels
recording their blocks.

Independently of the instance alignments, draw the words at all
retained vertices jointly under the symmetric model on the fixed tree.
At each site draw a uniform root letter and evolve it along the
retained edges. For each instance apply Lemma~\ref{lem:anchor}
with the word at its attachment vertex and drop the anchor.
Instances meeting at a vertex use the same word.
This requires no knowledge of the instance
parameters. Conditional on the sampled words the blocks have precisely
the required independent laws, by rooting each instance at its anchor.
A correct topology for the large tree gives every instance topology.
Restrict to the leaves of that instance and any one outside leaf,
suppress vertices of degree two and name the outside leaf as the anchor.

For large $n$, $\lceil c\log N\rceil\le\lceil c'\log n\rceil$,
since $\log N\le\log n+\log M$. Discard any excess sites from
the independent alignments and run the large-tree rule on the
simulated observation. Lemma~\ref{lem:product} gives success at least
$s$ for one $n$-leaf instance at the larger coefficient. Since $s$
can be arbitrarily close to one, the optimal error tends to zero.
At each $n$ an optimal mixed rule exists by compactness, or one may
take a rule within $1/n$ of the optimum.

The main theorem transfers this vanishing error to $H$ at coefficient
$c'$. Every guarantee for $H$ was already available from the full
alignment at the same length. Taking infima and letting $c'$ decrease
to $c$ proves the claimed equality, including the case in which no
finite coefficient suffices.
\end{proof}
\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}
A single pair loses the locations of all its differences. The
constraints across pairs can restore those locations up to a common
permutation. For symmetric evolution this is enough to evaluate
likelihood ratios. Outside that model the names of the letters may
matter even after the partitions have been recovered.

The comparison leaves the numerical constants in Roch's bounds
undetermined. It applies to a proposed upper-phase length whenever
\eqref{eq:eps} tends to zero. The estimate can be uninformative if
depth makes the alignment long or if the refresh probabilities shrink.
The construction for prescribed confidence uses closure under
joining trees. A molecular clock or a bound on depth need not survive
that operation.

\subsection{Open questions and promising directions}
How far can the length grow before exact counts lose statistical
information? The dimension estimate suffices even for a small fixed
ratio $k/n$ when the refresh bound is fixed. For larger ratios,
failure of the Boolean tests need not imply a loss of information.
One would need to exhibit different likelihoods within ambiguous
fibres that together have appreciable probability. The star example
illustrates the second issue on a fixed set of leaves.

Can one recover the partitions in polynomial time for all
$k=o(n)$? Enumeration pays for every Boolean assignment on a basis.
A possible approach is to look for quadratic relations among the
columns, since indicators of different letters of a single site
have zero product. A useful criterion would have to distinguish such
relations from those created by observing only a fraction of word
space.

\subsection{AI usage}
The-Anh Vu-Le directed the research. OpenAI Codex using GPT-6.2 and
GPT-6 developed the arguments and prepared the exposition, code
and Lean proofs. Separate AI reviews examined the source question,
prior work and proofs. No human verification of the mathematics
is claimed.

\subsection{Lean formalization}
The Lean development~\cite{lean} proves the finite comparison for
arbitrary alignment laws satisfying the stated symmetry and spread
conditions. It derives those conditions for independent sites on
edge paths with random marks and colors. It proves the bound from
terminal edges or from ordered parent edges with bounded multiplicity,
and proves exponential decay at sublinear length.

For Theorem~\ref{ext:confidence}, Lean proves the product bound
by finite minimax, the anchor simulation identity and the asymptotic
implication given a reduction from the larger tree problem to a rule
on independent instances. The construction of the joined tree,
restriction of its topology and the translation from binary trees
to the path hypotheses are on paper. The formal simulation uses
a choice of representative. The enumeration algorithm and its cost,
the star example and the interpretation in terms of minimax risks
and infima of coefficients are outside Lean.

\end{document}